\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\title{The row $k=301$ of the least-prime-factor problem for binomial coefficients}
\author{Zackary Loevseth\\Independent research}
\date{27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For every integer $n\ge602$, if the numerator interval $[n-300,n]$ contains a $301$-smooth integer, then $\binom n{301}$ has a prime divisor at most 301. Equivalently, every good coefficient in this row has deficiency zero throughout that range. As a consequence, $P^-(\binom n{301})\le\lfloor n/301\rfloor$ for every $n>90{,}601$.
The classical smooth-term divisibility obstruction bounds the possible smooth terms at each offset. This turns the all-$n$ question for this row into a finite computation. Exact local exponent restrictions and meet-in-the-middle matching leave 3,188 records, including 301 markers at $n=301$ and 2,887 in-range records with exact prime witnesses. Three implementations of the same reduction agree. Lean checks the local arithmetic, the classical smooth-divisor reduction for actual binomial coefficients, and the conditional finite-certificate and prime-bound implications. It does not verify the complete search or the row theorem. The result concerns a single row and leaves the general conjecture open.
\end{abstract}
\section{Statement and prior scope}
The main question here is whether any good binomial coefficient in row $k=301$ has positive deficiency for $n\ge2k$. Jarosz~\cite[Lemma B and the discussion of \texttt{def2.c}]{deficiency} reports a complete search through $k=200$. The methods in Sections 2 and 3 below have direct precedents in that work, including the search over smooth divisors at each offset and restrictions from the lowest digits. We treat one higher index without classifying the intervening rows.

The least-prime inequality is a consequence. Riasat~\cite[Conjecture 1.1 and Theorems 7.1--7.2]{riasat} verifies the inequality for $2\le k\le300$ and $n>k^2$, except at $(62,6)$, and covers a restricted family at $k=301$. Jarosz~\cite[Section 2]{jarosz} also screens bounded intervals in row 301 for exceptions to the least-prime inequality. Above the square that inequality permits a least prime larger than $k$, so this screen alone cannot establish the deficiency statement.
 
Let $P^-(m)$ denote the least prime factor of an integer $m>1$. An integer is $k$-smooth if it is positive and every one of its prime divisors is at most $k$. Call $\binom nk$ good if no prime at most $k$ divides it. Its deficiency, when good, counts the smooth terms in the numerator interval $[n-k+1,n]$.
 
\begin{theorem}
For every integer $n\ge602$, if any of $n,n-1,\ldots,n-300$ is $301$-smooth, then $\binom n{301}$ has a prime divisor at most $301$.
\end{theorem}
\begin{corollary}
For every integer $n>90{,}601$,
\[
 P^-\!\left(\binom n{301}\right)\le\lfloor n/301\rfloor.
\]
For $n\ge602$ the bound $\max(301,\lfloor n/301\rfloor)$ also holds.
\end{corollary}
\begin{proof}[Derivation of the corollary]
Let $k=301$, $q=\lfloor n/k\rfloor$ and $r=n-qk$. The numerator interval contains $qk=n-r$, including at both extreme remainders. If the coefficient has a prime divisor at most $k$, the maximum bound follows and the desired upper-region inequality holds since $q\ge k$. Otherwise the theorem implies that $qk$ is not $k$-smooth, so it has a prime divisor $p>k$. Such a prime divides $q$, hence $p\le q$. It divides the numerator product and cannot divide $k!$, hence survives in the coefficient.
\end{proof}
The theorem says precisely that a good coefficient has deficiency zero in the stated range. Moreover each of its 301 numerator terms then has a prime above 301. Such a prime cannot divide two different terms, whose difference is at most 300, and cannot divide the factorial denominator. Thus at least 301 distinct primes divide the coefficient in the good case. This is a consequence of the same row result, not a separate general deficiency theorem.
 
\section{Reduction to finitely many divisors}
The elementary reduction here applies to any integer $k\ge2$. Write $[x]_m$ for the least nonnegative residue. The factorial count gives
\[
 v_p\!\left(\binom nk\right)
 =\sum_{j\ge1}\left(\left\lfloor\frac{n}{p^j}\right\rfloor
 -\left\lfloor\frac{k}{p^j}\right\rfloor
 -\left\lfloor\frac{n-k}{p^j}\right\rfloor\right).
\]
Each summand is 0 or 1, equal to 1 exactly when $[n]_{p^j}<[k]_{p^j}$. There is no cancellation. Thus goodness requires $[n]_{p^j}\ge[k]_{p^j}$ at each power of each prime $p\le k$. Equivalently every base-$p$ digit of $n$ dominates the corresponding digit of $k$: a smaller digit at place $i$ fails the residue comparison modulo $p^{i+1}$, while digitwise domination suffices by summing. Once $p^j>k$, the digits through place $j-1$ suffice.
 
Suppose $n=t+r$, $0\le r\le k-1$, with $t$ a smooth term, and put $s=k-1-r$. For $m=p^j$ the exact identity
\[
 \left\lfloor\frac{k}{m}\right\rfloor-
 \left\lfloor\frac{r}{m}\right\rfloor-
 \left\lfloor\frac{s}{m}\right\rfloor
 =\mathbf1_{[r]_m\ge[k]_m}
\]
follows by writing $s=k-r-1$: the difference from the first two quotients in the last quotient is $\lfloor([k]_m-[r]_m-1)/m\rfloor$, either zero or minus one. In a good coefficient, for every $p\le k$ and the first $a=v_p(t)$ powers we have $[r]_{p^j}=[n]_{p^j}\ge[k]_{p^j}$. Therefore
\[
 a\le v_p(D_r),\qquad D_r=\frac{k!}{r!s!}=k\binom{k-1}r.
\]
Smoothness of $t$ handles the primes above $k$. Hence every potential counterexample to the theorem has $t\mid D_r$, with no assumption that $t$ is a multiple of $k$.
 
In particular a failure of the corollary above $k^2$ forces $t=qk$ to be smooth by the argument deriving the corollary, so $q\mid\binom{k-1}r$. The end positions $0,1,k-2,k-1$ force $q\le k-1$, impossible in the upper region. Unimodality and $r\le k-3$ give Riasat's equation (4):
\[
 k^2<n\le k\binom{k-1}{\lfloor(k-1)/2\rfloor}+k-3 .
\]
At 301 this upper bound is
\begin{center}\small\ttfamily
282216705346210632907513200861582895486490293657244890\par
35062178166605526176573717094434288922
\end{center}
where the lines are concatenated. Across all positions there are 7,420,328,662,724,630 choices of positive quotient divisor $q$, of which 7,420,328,662,675,383 have $q\ge301$. None satisfies the necessary quotient-divisibility condition with $q=301$: $300=6\cdot43+42$, so every $0\le r\le300$ is digitwise dominated by 300 in base 43, and $43\nmid\binom{300}r$. The number of choices with $301\le q\le903$ is 58,569. The main theorem's search covers all divisors of $D_r$, not just these quotient divisors.
 
\section{Exact local exponent restriction}
For $a\ge0$ and $z=p^a$, exact valuation $v_p(t)=a$ implies $t\equiv jz\pmod{pz}$ for some $1\le j<p$. Thus besides the residue inequalities at lower powers $p,\ldots,z$, goodness requires
\begin{equation}
 [r+jz]_{pz}\ge[k]_{pz}\text{ for some }1\le j<p.\tag{*}
\end{equation}
This also applies at $a=0$ with no lower-power tests. Given lower-digit domination, adding $jz$ changes digit $a$ to any value except its old value, so (*) fails precisely when the digits of $r$ and $k$ at index $a$ are both $p-1$. A failure at the next digit excludes only that exponent; a failed lower-power test excludes every larger exponent. The first power strictly above $k$ has $[r]_m<k=[k]_m$, so the allowed exponents are finite.
 
For the two original implementations, search A builds powers directly, trying every nonzero $j$ in (*) and stopping only when a lower-power test fails. Its products divide $D_r$ by the previous section. Search B begins with the exact GMP integer $D_r$, sieves primes and factors it, then walks its possible exponents using the digit exclusion instead of trying nonzero multiples. It includes primes absent from the divisor and the value 1 when permitted. A third implementation, developed independently from the frozen proof, counts prime factors of each integer in the factorial quotient and tests the greatest next attainable digit ($p-1$ unless that is the old digit, then $p-2$).
 
The separate automated review explicitly tested 31,070 exponent cases over 18,662 position--prime pairs, including 151 forced positive exponents and 110 with interior gaps. At $(r,p)=(5,2)$ the allowed exponents are exactly $\{1,3\}$; stopping on a failed exact-exponent test would lose exponent 3. At $(r,t)=(1,602)$ all local blocks pass but $v_2\binom{603}{301}=4$. Thus these filters are necessary conditions only; actual products require full verification.
 
\section{Exhausting the finite Cartesian products}
For each $r=0,\ldots,300$, form one block of all locally allowed powers of each prime. Unique factorization identifies every candidate $t$ with a unique tuple of block choices. Split disjoint blocks between two lists, so $t=xy$ occurs once per position. First require
\[
 [xy+r]_p\ge[301]_p,\qquad p\in\{P,101,61,19\},
\]
where $P=151$ except at $r=150$, when $P=103$. At this position the 151 requirement forces a factor 151 and offers little pruning. Omitting it at this stage is safe since final verification still checks every prime through 301. In both original searches the blocks at all four matching primes are left blocks, so right products are units at these primes; left products may have zero residue.
 
\paragraph{Search A.}
Generate the two lists recursively. Group left products by residue modulo $P$ and recover the required left class from the right inverse and each allowed first digit of $n$. Modulo $M=101\cdot61\cdot19$, enumerate the $2\cdot4\cdot3=24$ residues $u$ satisfying the three other tests on $u+r$ by the Chinese remainder theorem. For each multiply by the inverse of the right product modulo $M$, then visit every left entry in the corresponding linked list. Residue collisions retain their complete lists; zero left residues need no special exclusion.
 
\paragraph{Search B.}
Generate blocks in opposite mixed-radix order, group products by residues modulo $P\cdot101$ and counting-sort inside the groups. Construct incidence lists by testing each possible left residue $i$ against each nonzero right residue $j$ directly. Combine the compatible outer classes and the $4\cdot3$ compatible inner pairs modulo 61 and 19. The lists contain distinct entries and each compatible pair has a unique set of residues, including permitted zero left coordinates. This uses neither inverse lookup nor linked lists. Mixed-radix recovery inverts both enumerations, including forced first choices and singleton blocks.
 
\paragraph{Further pruning and exact witnesses.}
Both original searches apply the binary test, then full base-3 and base-7 tests, using moduli 512, 729 and 343. Next apply units digits at 103,157,79,47 (rechecking 103 at $r=150$ is harmless). Recover the full product with multiprecision integers using the retained indices, then test all digits or exact valuations at 5,11,17,19,31. For each remaining in-range candidate A uses the factorial-floor formula at all primes through 301 in ascending order, recording the first positive valuation. B uses the full digit conditions and then forms the integer binomial coefficient, divides by the first small divisor repeatedly and records its exact multiplicity. No probabilistic primality test enters.
 
\paragraph{Third implementation.}
The separate automated audit wrote a fresh search from the frozen texts before viewing the author programs and outputs. It puts all blocks at $151,103,101,61,19$ on the left and groups $P,101,61$ by direct residue compatibility in contiguous ranges. The fourth requirement at 19 is implemented by intersecting left residue bits with compatible right masks. It uses packed low bits for the binary test, residue products for full base-3/base-7 and further units tests, GMP reconstruction, and subtracts 301 from $n$ in base $p$, counting all propagated borrows for the actual valuation. Each borrow corresponds to a failed residue comparison. Its three-prime stage counts 34,125,583,192 matches. The four-prime and later counts agree separately at every position. This is an independent implementation of the same mathematical reduction and selected primes, not an independent analytic theorem.
 
\section{Arithmetic bounds and exact outcomes}
The original searches store component moduli below 129,000,000; the audit calculated the largest combined key 17,675,909, and other moduli 128,024,064 and 60,042,923. The generic bound of 16,390,160,707,028,269 on a residue product plus $r$ is less than $2^{64}$. Original partial lists have maximum lengths 31,457,280 and 4,718,592 for A's left and right, 25,165,824 and 7,864,320 for B, with ample room for 32-bit indices and prefix counts. All aggregate counts fit 64 bits, bounded by raw divisor totals. The original code checks array and partial-count limits and widens products. The third search stores multiprecision full integers and its larger residue modulus is the product $729\cdot343\cdot103\cdot157$, equal to 4,043,510,037. The maximal residue square plus 301 fits unsigned 64 bits. Its packed masks and low nine bits do not interfere with residue arithmetic. Its side sizes stay below twenty million. These bounds concern the archived machine model and implementations, assuming successful allocation and correct software/hardware.
 
All counts below count pairs $(r,t)$, not distinct $n$. The subset count with $301\mid t$ is not a successive filter.
\begin{center}\small
\begin{tabular}{lr}
\toprule
Stage & Count\\\midrule
All positive divisors of $D_r$ & 23,137,758,196,066,392\\
Allowed exact exponents & 2,671,719,179,806,376\\
Of these, $301\mid t$ & 842,692,406,605,226\\
Four simultaneous units digits & 8,217,354,204\\
Binary test & 1,025,810,074\\
Full base-3 and base-7 tests & 33,046,921\\
Further units digits & 299,758\\
Further full five-prime tests & 3,188\\
Markers at $n=301$ & 301\\
In-range exact prime witnesses & 2,887\\
In-range records lacking a witness & 0\\\bottomrule
\end{tabular}
\end{center}
The original per-position tables agree byte for byte, and the third table agrees per position. Witness fields are $r,t$, least prime and its exact positive valuation. All three sorted lists agree (independent archive records SHA-256 under bytewise line sorting \texttt{1db3bc4342bdf0dbe19f9177d2bde9fe}\allowbreak\texttt{7dcb01f9ece3bfb4c5bed6f778608ec1}). The zero markers are exactly $(r,301-r,0,0)$ for $0\le r\le300$. Both original implementations distinguish markers below 602 from an in-range record lacking a witness; the audit independently checks the marker and bad counts. The 2,887 finalists all have least prime at most 109. Multiplicities 1,2,3,4 occur 2,362,482,39,4 times respectively; 802 records have $301\mid t$ and $n>90{,}601$. The bound 109 applies only to these finalists.
 
The separate Python audit recomputes local counts starting from exact residue representatives, constructs the integer binomial coefficients for recorded nontrivial finalists, verifies minimum primes and exact multiplicities by successive division and independent valuation formulas. It also checks 259,835 central pilot records, their projection and the other six pilot records. The pilots reuse the main implementations, not two further independent algorithms. The original unpruned divisor scan covers 8,448,088 pairs at 34 edge positions $\min(r,300-r)\le16$; the independent raw scan extends this to 185,395,288 pairs at 50 positions $\min(r,300-r)\le24$, without exponent or join filters. The latter has 2,789 pairs below 301 and 50 at 301, and no good coefficient above 301 in that check.
 
\begin{proof}[Proof of the theorem]
If there were a good coefficient at $n\ge602$ with a smooth numerator term $t=n-r$, the divisibility argument forces $t\mid D_r$. Each exact exponent would then pass the local tests and its product choice would occur in the Cartesian search for this $r$. All initial and later filters are necessary conditions for goodness, so the record would reach final verification. By the exhaustive count reported above there are no in-range unwitnessed records. Every in-range record has a verified positive valuation at a prime at most 301, contradicting goodness. This proves the stated row theorem by finite computation and the proof of coverage.
\end{proof}
\section{Controls, formal scope and reproducibility}
The record marker $n=301$ has binomial coefficient one, which is outside the theorem. The valuations at 2 for $n=601,602,90{,}601,90{,}602$ are respectively 4,5,4,5. The archived control compares literal scans above $k^2$ for $2\le k\le12$ up to the safe upper cutoff with divisor/valuation enumeration and recovers the sole exception $(62,6)$, coefficient 61,474,519 and least prime 19. The original short-strip check directly scans all 181,502 integers $90{,}602\le n\le272{,}103$, finding least prime at most 17. The independent check confirms the whole strip by an exact binomial recurrence, in addition to scanning all 19,999,399 integers from 602 to 20,000,000 in row 301. This independent scan records 23 as the largest least prime on that interval. Jarosz~\cite[Section 2]{jarosz} previously screened the interval for exceptions to the bound in Erd\H{o}s problem \#1094. The independent review also checks row 300 above the square using separately computed local quotient exponents and residue classes, and reproduces 4,039,944 short-quotient cases across rows 61--300. These are controls of prior or bounded results, not additional new rows.
 
The strong conclusion must not be confused with a claim that $P^-$ is always at most 109. The independent diagnostic constructs a good coefficient as follows: let $L$ be the product over primes through 301 of each prime's first power above 301; take $q=168L-1$, $n=301q+300$. Its recorded exact checks give deficiency zero, $q\mid\binom n{301}$ and least prime 307. This illustrates the good case of the corollary and why the maximum over the finalist list is not a universal bound.
 
The original \texttt{run.sh} uses 64-bit Linux, GCC/G++, OpenMP, GMP development headers and Python 3. It saves new outputs in a fresh directory. The archived independent replay used three OpenMP workers, GCC/G++ 14.2.0, GMP, Python 3.12.14 and Lean 4.19.0 (x86-64 Linux). It completed successfully including the final cutoff comparison; all 14 regenerated output files matched the frozen copies byte for byte. The separate audit offers \texttt{reproduce.sh} and a standalone third search with a Python witness checker. These are offline computations; historical search scripts are not invoked. No fresh heavy replay is asserted here. A witness list by itself cannot certify that no candidates are missing: the exclusion depends on the analytic reduction, complete iteration/joins, inspected source, integer bounds, exact checks and completed compiled searches. The underlying compilers, GMP and platform behavior are not formally verified.
 
The archived Lean file \texttt{Local.lean} establishes two local implications in natural numbers. Write $V(p,x,N)=\sum_{j=1}^N\lfloor x/p^j\rfloor$. \texttt{Smooth301.full} assumes $p>0$, $k\le n$, $k=r+s+1$, $n=t+r$, $p^a\mid t$, $a\le N$, and the no-carry equalities $\lfloor n/p^j\rfloor=\lfloor k/p^j\rfloor+\lfloor(n-k)/p^j\rfloor$ for all $j>0$. It proves $V(p,r,N)+V(p,s,N)+a\le V(p,k,N)$. \texttt{Smooth301.exactDigit} assumes $p>0$, $k\le n$, $n=t+r$, $p^a\mid t$ but $p^{a+1}\nmid t$, and the same no-carry equalities; it concludes the existence of the nonzero next-digit representative in (*). The audit checked the actual theorem signatures and axiom reports, containing only \texttt{propext} and \texttt{Quot.sound}. Neither result formalizes the identification of prime valuations, factorization of candidate integers, primality, compiled search exhaustion, or the full theorem.

A subsequent Lean companion uses Lean 4.37.0-rc1 and Mathlib to replay the two local implications and connect them to actual natural-number binomial coefficients via Kummer and Legendre factorization theorems. For $k\le n$, $0\le r<k$, $n=t+r$ and $t>0$, it proves that for every prime $p\le k$ excluded by goodness, the prime exponent of $t$ is at most the corresponding exponent of $D_r$. It also proves that every $k$-smooth divisor of $t$ divides $D_r$ under goodness, including the smooth part in the classical observation attributed below. The actual binomial no-carry and local nonzero next-digit restrictions are formalized. A finite set of divisor candidates is defined over all offsets, with a proof that each hypothetical good coefficient with a smooth term yields a member. A finite-certificate implication and its filtered version leave the exact witness and necessary-filter hypotheses explicit. The prime-divisor bound is proved conditional on the row's smooth-term theorem, rather than asserted unconditionally. The companion also proves $43\nmid\binom{300}r$, hence $301\nmid\binom{300}r$, for every $0\le r\le300$; this excludes the quotient 301 under the necessary quotient-divisibility condition. Fifteen named theorem targets are locally kernel-checked using only the standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The complete exact-exponent optimization, Cartesian block generation, meet-in-the-middle joins, witness exhaustion and full row theorem remain outside the formalization. The complete row theorem is not certified by this companion.

The selected ancillary source and text records permit restoration of the original A/B/pilot programs, their original runner and controls, as well as the independent third search and its checker. The restoration script verifies the recorded SHA-256 of each original file before writing it in a fresh directory; it does not run the searches. The TeX-only source package does not include these files. The searches are resource-intensive. The selected files were restored with exact checksum checks, and the independent cross-check and witness checker were rerun on the archived outputs, reproducing the agreement of all 301 position rows and all 3,188 final records, including 2,887 in-range witnesses. The exhaustive searches themselves were not rerun in that check.

\section{Prior art and limitations}
\paragraph{Reduction and search.}
Riasat~\cite[Section 4, pp.~6--7]{riasat} credits Erd\H{o}s, Lacampagne and Selfridge~\cite[Lemma 2]{els} with the following observation. For a good coefficient and every offset $0\le r<k$, the $k$-smooth part of $n-r$ divides $D_r=k\binom{k-1}r$. The attribution here follows Riasat. Theorem 4.1 and equations (3)--(4) there concern the special term $qk$ and an upper cutoff for a failure above the square. For the stronger deficiency question, the finite search instead ranges over every $t\mid D_r$ at every offset, as in Section 2. Neither cutoff is a restriction of the theorem to a sampled interval.

Jarosz's lower-digit restrictions~\cite{deficiency} and Riasat's exponent caps and meet-in-the-middle residue matching~\cite[pp.~14--15]{riasat} precede this computation. The test in Section 3 also checks the next digit for an exact exponent, so the permitted exponents can have gaps. We make no claim of priority for this filter or for the row calculation.

\paragraph{Overlapping ranges.}
In row 301 the family in Riasat's Theorem 7.2 has $q=\binom{300}{r}$, $n>90{,}601$ and $\min(r,300-r)\le70$. The 138 cases checked by the audit belong to this prior range. Jarosz~\cite{jarosz} reports checks from $2k$ through $2\cdot10^7$ for $301\le k\le3000$ and through $20k$ for $301\le k\le100000$. Below the square, the exception search~\cite{lower} through $k=10^7$ and prime-window bounds~\cite{window} for $239\le k\le10^7$ overlap the lower interval. Zhang's withdrawal notice~\cite{zhang} identifies a reversed no-carry condition in the earlier deficiency-one argument.
 
The theorem excludes positive deficiency only for $k=301$ and $n\ge602$. The upper-region corollary treats this row of Riasat's Conjecture 1.1. We draw no broader conclusion from controls below 602. The proof relies on finite computational exhaustion with a coverage argument. Full formal verification of the row theorem and an exhaustive literature comparison remain open.
 
AI assistance was used in proof preparation, implementation of the finite searches and arithmetic checks, the independent automated reconstruction and audit, manuscript editing, and the subsequent Lean formalization. The separate reconstruction used the frozen mathematical claim and proof before inspection of the original search implementations and outputs. The compiler checks reported for the new companion were performed in the pinned Lean environment. The reported full-search results are from the archived runs and the final witnesses were checked anew; the separate proof-assistant checks concern the stated components. These computational and model-assisted checks are distinct from conventional peer review.

\end{document}